\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype,xcolor}
\definecolor{crossblue}{RGB}{24,70,146}
\definecolor{citegreen}{RGB}{0,104,74}
\definecolor{urlpurple}{RGB}{117,40,145}
\usepackage[colorlinks,linkcolor=crossblue,citecolor=citegreen,
 urlcolor=urlpurple,breaklinks=true,pdfauthor={twinheterodox},
 pdftitle={Every infinite Lambert subseries with at most three prime factors per exponent is irrational}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\TT}{\mathcal T}
\newcommand{\BB}{\mathcal B}
\newcommand{\dx}[1]{\left\|#1\right\|}
\title{Every infinite Lambert subseries with at most\\
three prime factors per exponent is irrational}
\author{twinheterodox\\{\small Prepared with Codex}}
\date{}
\begin{document}
\maketitle

\begin{abstract}
We prove that \(\sum_{n\in E}1/(b^n-1)\) is irrational for every
integer \(b\ge2\) and every infinite set \(E\) of positive integers
in which all but finitely many members have at most three prime
factors, counted with multiplicity. We may mix primes, products of
two primes and products of three primes in any way, allowing repeated
factors. In particular, if an infinite selection gives a rational
sum at base two, it must include infinitely many exponents with
at least four prime factors.
\end{abstract}

\section{Can adding terms make the sum rational?}

Tao and Ter\"av\"ainen \cite[Theorem~1.3]{tt} proved that
\[
                  \sum_{p\ {\rm prime}}\frac1{2^p-1}
\]
is irrational. Suppose we may add the term \(1/(2^n-1)\) for any
product of two or three primes. We can include \(4\) and \(6\),
skip \(8\), and include \(12=2^2\cdot3\) without including
\(18=2\cdot3^2\). Can we make the sum rational?

We prove that the answer is no. We may even remove any of the
original terms, provided we end up with infinitely many terms.
Write \(\Omega(n)\) for the number of prime factors of \(n\)
counted with multiplicity. Thus \(\Omega(1)=0\) and
\(\Omega(8)=\Omega(12)=\Omega(30)=3\).

\begin{theorem}\label{main}
Let \(b\ge2\) be an integer and \(E\) an infinite set of positive
integers. If \(\Omega(n)\le3\) for all but finitely many \(n\in E\), then
\[
 S_E(b)=\sum_{n\in E}\frac1{b^n-1}
 \quad\text{is irrational.}
\]
\end{theorem}

A semiprime is a product of two primes, possibly equal. Every
infinite selection of semiprimes alone gives an irrational sum. So does every infinite selection of products of
exactly three primes. Apart from finitely many exceptions the theorem
allows us to choose freely among all seven forms
\[
                 p,\quad p^2,\quad p^3,\quad pq,\quad
                 p^2q,\quad pq^2,\quad pqr,
\]
where different letters denote distinct primes.

Erd\H{o}s and Graham \cite[p.~62, (iii)]{eg} asked whether \(S_E(2)\)
is irrational for \emph{every} infinite set \(E\) of positive integers.
Theorem~\ref{main} gives the following necessary condition for a
negative answer to \href{https://www.erdosproblems.com/257}{Erd\H{o}s
Problem~257}.

\begin{corollary}\label{counter}
If \(E\) is infinite and \(S_E(2)\) is rational, then infinitely many
members of \(E\) have at least four prime factors counted with multiplicity.
\end{corollary}

\subsection{A sum already known to be normal}

Let \(p_1,p_2,\ldots\) be the primes in increasing order. Consider
\[
 \sum_{j\ge1}\left(\frac1{2^{p_j}-1}+\frac1{2^{p_j^2}-1}
                       +\frac1{2^{p_jp_{j+1}}-1}\right).
\]
Ringer \cite[Corollary~7.4]{ringer} proves that the entire sum
is normal in base two, meaning that every binary
string of length \(k\) occurs with limiting frequency \(2^{-k}\).
The corollary applies because \(\sum_p1/p\) diverges while the
exponents added to the primes satisfy
\[
 \sum_{j\ge1}\left(\frac1{p_j^2}+\frac1{p_jp_{j+1}}\right)
 \le 2\sum_p\frac1{p^2}<\infty .
\]

Two other results cover the parts separately. Jha \cite[Theorem~1.1]{jha}
proves irrationality for the first two sums together. His theorem
allows any infinite selection of primes, prime squares and prime
cubes, since the coefficients at primes are bounded by one and
the higher powers contribute at most \(\sum_p(p^{-2}+p^{-3})\)
to his summability condition. Our earlier theorem \cite[Theorem~1]{pairs}
covers the last sum, allowing any infinite selection of products
of two distinct primes. These two results alone do not settle the
example, since two irrational numbers can have a rational sum.

Our earlier results also cover all products of three distinct
primes \cite[Theorem~1]{products} and allow us to color the primes
with finitely many colors, each used infinitely often, then select
squarefree products by the number of factors of each color
\cite[Theorem~1]{classes}. Even the consecutive pairs above escape
this rule. Two sufficiently far apart primes of the same color have
disjoint sets of neighbors in the prime list, yet a color rule would
give them the same partners outside the pair.

\subsection{Adding exponents with divergent reciprocal sum}\label{blocks}

We now choose a set of products of three distinct primes whose
reciprocals have divergent sum. Group the primes in increasing order,
ending each group as soon as the sum of its reciprocals reaches
or exceeds one. The first group is \(2,3,5\),
with sum \(31/30\). Start again at \(7\). Every group ends since
the sum of the prime reciprocals diverges.

Take the groups three at a time. Select all products with one prime
from each group in the same block of three groups.
To see why a finite coloring cannot make this selection,
pick one triple from each block in increasing prime order. Two triples
must have the same ordered colors. Swapping their last primes preserves
the number of primes of each color but gives two omitted products.

Erd\H{o}s \cite[p.~222]{erdos} proved irrationality at base two for
pairwise coprime exponents with finite reciprocal sum and stated that
one could omit coprimality. Cook \cite[Theorem~A.1]{cook} proves
the extension. Here the reciprocal sum in each block is the product
of its three group sums, hence at least one.

In fact, for every cutoff \(R\), the integers divisible by some
selected product greater than \(R\) have natural density one. To see
this, start beyond \(R\) and consider finitely many whole blocks.
For a uniformly chosen residue modulo the product of their primes,
the events of divisibility by individual primes are independent.
For each group \(G\) the probability of a divisor from \(G\) is
\[
 1-\prod_{p\in G}(1-1/p)\ \ge\ 1-\exp\Big(-\sum_{p\in G}1/p\Big)
 \ \ge\ 1-e^{-1}.
\]
The probability of finding no selected divisor in these \(h\) blocks
is at most \((1-(1-e^{-1})^3)^h\). Periodicity gives the same
bound on the upper density of integers missed. Let \(h\) tend to infinity.

This also puts the example beyond Ringer's fractional moment
condition \cite[Theorem~9.6, (9.2)]{ringer} and Cook's mixed criterion
\cite[Theorems~1.2, 3.1, 4.1]{cook}. For the former, the indicator
of having such a divisor is bounded by any positive power of their
count, whose mean would have to tend to zero uniformly in the length
of the averaging interval. For the latter we recall the argument of
\cite[\S8]{pairs}. For squarefree \(a\), Cook multiplies \(1/a\) by
\(h_P(a)/(b^{h_P(a)}-1)\), where \(h_P(a)=\prod_{p\in P,\,p\mid a}p\).
Since \(P\) is a fixed finite set of primes, this multiplier takes
only finitely many positive values. The part satisfying the weighted
condition therefore has finite reciprocal sum. In the remaining part Cook's finite sets
\(F_j\) have majorants
\(\sum_{d\mid n}c_{j,d}\) for the indicator that some member of
\(F_j\) divides \(n\), with \(c_{j,d}\ge0\) and
\(\sum_{j,d}c_{j,d}/d<\infty\). Once \(R\) exceeds every element
of the first \(m\) sets, the proportion hit by the remaining sets
up to any \(X\) is at most \(\sum_{j>m,d}c_{j,d}/d\), since
\(\lfloor X/d\rfloor/X\le1/d\). Both parts would therefore have
vanishing tail density.

Now return to the opening question. Add to the prime sum the terms
for all the triples in these blocks. We may also include or omit
the term for each prime square independently. The added exponents
still have divergent reciprocal sum, and for each \(R\) almost every
integer is divisible by a selected triple greater than \(R\).
Theorem~\ref{main} proves that every such sum is irrational.

\section{What changes when a prime is removed?}\label{idea}

We may remove \(1\) and the finitely many exponents with
\(\Omega(n)>3\), since this changes the sum by a rational number.
For the rest of the proof \(1\le\Omega(n)\le3\) for every \(n\in E\).
Let \(F(y)\) count the members of \(E\) dividing \(y\), and let
\(\omega(y)\) count the \emph{distinct} prime divisors of \(y\).
Expanding the summands geometrically gives
\[
 S_E(b)=\sum_{y\ge1}b^{-y}F(y),\qquad
 F(y)\le 3t+3\binom{t}{2}+\binom{t}{3},\quad t=\omega(y).
\]
Indeed, one prime can supply \(p,p^2,p^3\), a pair can supply
\(pq,p^2q,pq^2\), and three distinct primes can supply only \(pqr\).
In particular \(F(y)\ll(1+\log y)^3\). All logarithms without a
subscript are natural.

If \(S_E(b)\) were rational, we could choose an integer \(L\ge1\)
with \(LS_E(b)\in\Z\). Multiplying by \(b^m\) and removing the first
\(m\) terms gives
\begin{equation}\label{tail}
 \TT(m)=L\sum_{k\ge1} b^{-k}F(m+k)\in\Z
 \qquad(m=0,1,2,\ldots).
\end{equation}
We call \(k\) the depth in this tail. Following Tao and
Ter\"av\"ainen \cite[Theorem~1.3 and \S\S5.1--5.2]{tt}, we combine
tails at different starting points. At the first several depths the
common divisor counts will cancel. The corrections can survive,
so we arrange for many tails to share them.

\subsection{Three divisions leave a fixed answer}

Suppose two arguments are obtained by dividing the same integer
by different primes. Their divisor counts start from a common
value. How much does each division cost? If \(5\nmid v\), dividing
\(5v\) by \(5\) can lose \(5\) and \(20\), but it cannot lose \(25\),
even if we selected all three. Exactly one copy of \(5\) is present.

Write \(v_d(a)\) for the exponent of a prime \(d\) in \(a\). For
distinct primes \(d,q,r\) define
\[
 \begin{aligned}
 G_d(y)&=\#\{a\in E:v_d(a)=1,\ a/d\mid y\},\\
 J_{dq}(y)&=\#\{a\in E:v_d(a)=v_q(a)=1,\ a/(dq)\mid y\},\\
 w_{dqr}&=\mathbf 1_{\{dqr\in E\}}.
 \end{aligned}
\]
The cofactor \(a/d\) in \(G_d\) has at most two prime factors,
and \(a/(dq)\) in \(J_{dq}\) has at most one. Either cofactor can
equal \(1\).

If \(\gcd(v,dqr)=1\), then
\begin{equation}\label{delete}
 F(v)=F(dv)-G_d(qdv)+J_{dq}(rqdv)-w_{dqr}.
\end{equation}
Indeed, adjoining \(d\) adds \(G_d(dv)\) to \(F(v)\).
Adjoining \(q\) increases that count by \(J_{dq}(qdv)\).
Adjoining \(r\) increases this last count by just \(w_{dqr}\),
since the three specified primes exhaust the allowed factors.

For example take \(v=12\), \((d,q,r)=(5,7,11)\) and suppose the
selected divisors of \(4620=12\cdot5\cdot7\cdot11\) are
\(5,12,20,70,385\). We may also select \(25\), which cannot divide
\(4620\). The four terms on the right give
\[
 \underbrace{3}_{5,12,20}
 -\underbrace{3}_{5,20,70}
 +\underbrace{2}_{70,385}
 -\underbrace{1}_{385}=1 .
\]
Only \(12\) divides \(v\). For products of four distinct primes we
would still have to count the prime divisors that complete
\(5,7,11\) to a selected product.

\subsection{Many integer tests and one choice of bits}\label{bits}

Take \(K=4g\), where \(g\) will tend to infinity. We call \(1\le k\le K\)
early depths and \(\kappa=K+1\) through \(H=K^8\) retained depths.
We shall form \(D\) integer tests, each a signed sum of \(s=12^g\)
tails~\eqref{tail}. In each test we single out one term at depth
\(\kappa\) with positive sign. Call it the signal. We aim to give
each signal a contribution close to either zero or \(1/2\), at our
choice. The contribution of the other retained terms should be small.
Even in base two we can afford a polynomial in \(K\) in the mean
size of each coefficient, since
\begin{equation}\label{budget}
 s b^{-K}\le (12/16)^g .
\end{equation}

The obstruction comes from the early terms. If those terms could
respond independently in each test, they might always supply the
missing half. Suppose, for instance, that two tests share the same
early contribution modulo one. Giving the first a signal of zero and
the second a signal of \(1/2\) leaves at least one of the two totals
at distance \(1/4\) or more from an integer. Write \(\dx{x}\) for distance to the nearest integer.
It suffices to limit the number of different ways the early terms
can respond. The following observation, used for prime pairs in
\cite[\S4]{pairs}, explains how little we have to know about the
early terms.

\begin{lemma}\label{bit}
Suppose that the vectors of early contributions modulo one lie in
a fixed finite list \(\mathcal A\subset(\mathbb R/\Z)^D\), where
\(D\to\infty\) and \(\log|\mathcal A|=o(D)\). For all sufficiently
large \(D\) there are bits \(\xi_\nu\in\{0,1\}\) such that
\begin{equation}\label{lower}
 \frac1D\sum_{\nu=1}^D\dx{a_\nu+\xi_\nu/2}\ \ge\ \frac1{16}
 \qquad\text{for every }a\in\mathcal A .
\end{equation}
\end{lemma}

\begin{proof}
Choose independent fair bits. For fixed \(a\), in each coordinate
at least one bit gives distance at least \(1/4\). If \(U\) counts
such coordinates, then \(\E 2^{-U}\le(3/4)^D\). Consequently
\(\Pr(U<D/4)\le(2^{1/4}3/4)^D\). The base is less than one, so the
sum of these bounds over the list tends to zero. With \(D/4\)
such coordinates the average is at least \(1/16\).
\end{proof}

We can therefore fix the bits \emph{before} choosing the integers in
the tails. The rest of the proof has three tasks. First, we construct
the tests and the short list using \eqref{delete}. Next, we arrange
the desired contribution at each signal by prescribing prime divisors.
Finally, we sample a single integer that supplies the starting points
for all the tests, and show that integrality forces the average
in \eqref{lower} to be small.

For prime pairs \cite[\S\S2--4]{pairs} one change of variable
sufficed to share the remaining counts. Here \eqref{delete} leaves
two counts to share. The second change must work with shifts made
from primes whose sizes we cannot control. Section~\ref{share}
shows how to bound the number of tests independently of those sizes.
In Section~\ref{marks} we use prime cubes to ensure that the same
construction handles all seven forms of exponent together.

\section{Cancelling the common divisor counts}\label{rows}

The tests will be made in three stages. At the first stage, let the
starting points be \((x-B_j)/d_j\) with \(d_j\) prime. At depth \(k\),
multiplication by \(d_j\) gives
\[
 x+h_{jk},\qquad h_{jk}=kd_j-B_j.
\]
To cancel the first term on the right of \eqref{delete}, we need the
signs to sum to zero at every common shift \(h_{jk}\) at an early
depth. Later we want every shift separate, so we can prescribe
prime divisors at a single position. For example, the two shifts
\(5k\) and \(11k-6\) coincide at depth one and separate at depth
two, where they give \(10\) and \(16\). Subtracting the two
corresponding tails cancels their common divisor count at depth one,
leaving the corrections in \eqref{delete}.

\subsection{Twelve rows for four depths}

A binary choice for each early depth would give \(2^K\) rows and
lose the entire gain in \eqref{budget} at \(b=2\). We recall the
four-depth construction of \cite[Lemma~4]{powers} in the form
used in \cite[\S3]{pairs}. Products of direction binomials give such
signed arrays in discrete tomography \cite[\S2]{ht}.

Start with vectors \((2,2),(3,6),(Q,3Q),(1,4)\), where
\(Q=10(H+1)\). Give each subset sum \((j,\gamma)\) the sign
\((-1)^{\#\text{chosen vectors}}\). At depth \(k=1,2,3,4\),
flipping the vector of slope \(k\) keeps \(kj-\gamma\) unchanged
and reverses the sign. Also \((2,2)+(1,4)=(3,6)\). We can cancel
these opposite copies whether or not we have chosen \((Q,3Q)\).
This leaves twelve rows. Here are the six choices before the optional
addition of \((Q,3Q)\), which reverses the sign.
\[
\begin{array}{c|rrrrrr}
 j&0&1&2&4&5&6\\
 \gamma&0&4&2&10&8&12\\
 \text{sign}&+&-&-&+&+&-
\end{array}
\]

For block \(v=0,\ldots,g-1\), replace each \((j,\gamma)\) in this
twelve-row array by \(Q^{2v}(j,\gamma+4vj)\). Add one choice per
block and multiply signs. The resulting \(s\) first coordinates \(j\)
are distinct by base-\(Q\) expansion. Write \(\gamma_j,\sigma_j\)
for their second coordinates and signs, so \(\gamma_0=0,\sigma_0=1\).
Put \(e_{jk}=kj-\gamma_j\). At each early depth the corresponding
block gives
\begin{equation}\label{balance}
 \sum_{j:\ e_{jk}=e}\sigma_j=0\qquad(e\in\Z).
\end{equation}
At a retained depth write \(w=k-4v\ge5\). The two digits contributed
by block \(v\) to \(e_{jk}\) are one of
\[
 0,\quad w-4,\quad 2w-2,\quad 4w-10,\quad 5w-8,\quad 6w-12
\]
and either \(0\) or \(w-3\). The six entries increase strictly, and
all digits lie in \([0,Q)\). Thus at any fixed retained \(k\) the
\(e_{jk}\) are distinct. We shall need the size estimate
\begin{equation}\label{e0}
 E_0=1+\max_{j,\,1\le k\le H}|e_{jk}|,\qquad
 \log(2E_0)=O(K\log H),
\end{equation}
which follows from \(j<Q^{2g}\) and \(0\le\gamma_j\le Kj\).

\subsection{Prime denominators and a common progression}

Reserve a fixed set \(\Gamma\) of at most two primes, possibly empty.
In Section~\ref{marks} we choose this set from \(E\) alone. All
constructions here work for any such choice. All primes used as
denominators, called row primes, will lie outside \(\Gamma\).

We use the Green--Tao theorem \cite[Theorem~1.1]{gt} three times
in the following form. For any finite set of nonnegative indices we
can make the terms at these indices of an arithmetic progression
prime, larger than any prescribed bound, with step a multiple of
any prescribed positive integer and as large as desired. Indeed,
take a sufficiently long progression of primes, discard an initial
segment and pass to a subprogression of sufficiently large prescribed
stride. We include index zero and at least one positive index.
The initial term and step are coprime since a common prime divisor
would divide two distinct primes.

Choose primes \(d_j=a+A j>\max(2E_0,H,\max(\Gamma\cup\{1\}))\)
with \(A>H\). Put \(B_j=A\gamma_j\), so
\[
 h_{jk}=ka+A e_{jk}.
\]
The residue modulo \(A\) recovers \(k\) through \(H\).
Thus all retained shifts are distinct, and \eqref{balance} holds
with \(h_{jk}\) in place of \(e_{jk}\). By the Chinese remainder
theorem choose a class \(x_0\) modulo \(W_0=\prod_j d_j^2\) with
\(x_0\equiv B_j\pmod{d_j^2}\) for every \(j\).
For \(x\) in this class, \(x+h_{jk}\equiv kd_j\pmod{d_j^2}\)
through depth \(H\), so division removes \(d_j\) completely.
At retained depths no other \(d_{j'}\) divides \(x+h_{jk}\).
Modulo \(d_{j'}\) it equals \(A(e_{jk}-e_{j'k})\), nonzero
by the choice of the primes.

\section{Sharing the two corrections}\label{share}

Arrange the \(D\) tests in a rectangular table. Each entry is a
whole test, with its own copy of the \(s\) signed tails. Fix one
tail \(j\) and an early depth \(k\). We want to share the two
corrections in \eqref{delete} in different directions.

Give column \(i\) a prime \(q_i\) and row \(\ell\) a prime \(r_\ell\).
Along a row we want many equal arguments of the first correction
\(G_{d_j}\). For the second correction \(J_{d_jq_i}\) we work
down a column. Here \(i\) must stay fixed, since changing \(q_i\)
changes which selected divisors we count.

First build one row by choosing offsets \(C_i\) and putting
\(x_i=(y-C_i)/q_i\). The argument
of \(G_{d_j}\) becomes \(y+q_i h_{jk}-C_i\), so two columns share
that count whenever their shifts agree. Then use new offsets
\(C'_\ell\) to form \(y_\ell=(n-C'_\ell)/r_\ell\) from a common integer
\(n\). At both steps the retained shifts must stay distinct.

\subsection{The common construction}

We describe the operation once, as in the prime-pair argument
\cite[\S4]{pairs}. Suppose \(x\) is required to lie in a class
\(x_0\bmod W_0\), and we have finitely many shifts \(h\) through
depth \(H\). Choose integer pairs \((U_i,V_i)\) with distinct
nonnegative \(U_i\). For each retained \(h\) require the numbers
\(hU_i-V_i\) to be distinct as \(i\) varies. Take primes
\[
 q_i=\alpha+\Delta U_i,\qquad C_i=\Delta V_i,\qquad
 \rho_i(h)=q_i h-C_i=\alpha h+\Delta(hU_i-V_i).
\]
Choose \(\Delta\) divisible by \(W_0\) and larger than all absolute
shift differences. Choose the primes beyond all old row primes,
the reserved primes, the number of shifts, and the absolute differences
of the projections \(hU_i-V_i\) at each retained \(h\). These
requirements are finite before we choose the progression.

For each \(i\), choose \(t_i\) different from every \(-h\bmod q_i\).
Prescribe
\begin{equation}\label{crt}
 y\equiv\alpha x_0\pmod{W_0},\qquad
 y\equiv C_i+q_i t_i\pmod{q_i^2}\quad\text{for every }i .
\end{equation}
Then \(x_i=(y-C_i)/q_i\) is integral and belongs to the old class
since \(q_i\equiv\alpha\) and \(C_i\equiv0\pmod{W_0}\).
Also \(y+\rho_i(h)=q_i(x_i+h)\), with \(q_i\nmid x_i+h\)
through \(H\). For \(i'\ne i\), reduction modulo \(q_{i'}\) gives
\[
 y+\rho_i(h)\equiv
 \Delta\big((hU_i-V_i)-(hU_{i'}-V_{i'})\big)\pmod{q_{i'}} .
\]
This is nonzero at retained positions. Finally, reducing
\(\rho_i(h)\) modulo \(\Delta\) recovers \(h\), and at retained
positions the projection then recovers \(i\). Thus all the retained
shifts remain distinct. The new modulus is \(W_0\prod_i q_i^2\).

\subsection{The first family of digits}

To make two projections agree we use a quadratic. For example,
\(2z-z^2\) has the same value at \(z=0,2\) and also at \(z=-1,3\).
In general \(ez-z^2\) identifies \(z\) with \(e-z\). We need many
such pairs for each early shift, whose \(e=e_{jk}\) can depend on \(j\).

Put
\[
 R=20E_0,\qquad u=10K,\qquad m=Ku.
\]
Use \(m\) places, \(u\) of each type \(t=1,\ldots,K\).
At a place of type \(t\) the digit \(z\in[-R,R]\cap\Z\)
contributes the pair
\[
 (z+R,\ ta z+A z^2).
\]
Add the digit pairs with weights \(B^l\), \(0\le l<m\), for a
common radix \(B\) to obtain \((U_i,V_i)\). There are
\(D_1=(2R+1)^m\) choices. At shift \(h=h_{jk}\) the difference
of the projections for two digits is
\begin{equation}\label{digit}
 (z-z')\big(h-ta-A(z+z')\big).
\end{equation}
At retained depths \(k> K\) the second factor is nonzero modulo
\(A\) since \(1\le k-t<H<A\) and \((a,A)=1\).
Take \(B\) larger than \(2R\) and all absolute one-place projection
differences at retained shifts. Then the first coordinates and the
retained projections are injective on digit strings. In either
case the lowest differing place already gives a nonzero difference
after division by its radix power and reduction modulo \(B\).

At early depth \(k\), the \(u\) places of type \(k\) identify \(z\)
with \(e_{jk}-z\). At least \(2R+1-|e_{jk}|\) digits have their
reflections in the interval. At most one is fixed, so each such
place gives at most \(3(2R+1)/4\) outputs. For fixed early \(j,k\),
the number of different \(\rho_{ijk}=\rho_i(h_{jk})\) is therefore at
most \(D_1(3/4)^u\). We can bound the number of sums by the product
of the numbers of one-place outputs even if a sum has several expansions.

Apply \eqref{crt}, additionally taking \(\Delta\) divisible by
\(A\), by \(p^3\) for every \(p\in\Gamma\), and by every prime
up to \(2D_1\). The cubes will let us count repeated factors.
The small prime multiples will let us avoid unwanted divisors at
all signals together. Write \(y_0\bmod W_1\) for the new class.

\subsection{A common set for the second reflection}\label{box}

We want to repeat this saving down each column, now with the
shifts \(\rho_{ijk}\). There is a crucial difference between
the size of a prime and the number of tests. Large primes may
force us to sample very far out, which we can do for fixed \(K\).
But the sieve in Section~\ref{sieve} must control \(sD\) tails
at once. Its error bound involves \(\log(2+sD)\), which we need
to keep polynomial in \(K\).

Giving each shift its own set of digit places could cost as many
as \(sKD_1\) types. Even using one type per depth, we cannot simply
choose an interval long enough to contain all the new reflection
centers. Its length would depend on the size of the prime progression.
We need a bound on the \emph{number} of digits in terms of \(K\)
alone.

Subtract the common depth term and put
\(v_{ijk}=\rho_{ijk}-\alpha ka\). At place \(l\) of type \(t\)
the contribution to \(h_{jk}U_i-V_i\), before multiplication by
\(B^l\), is
\[
 a\big[k(z+R)-tz\big]+A\big[e_{jk}(z+R)-z^2\big].
\]
The other term in \(v_{ijk}\) is \(\alpha A e_{jk}\). Hence all
early \(v_{ijk}\) are in a single finite set
\begin{equation}\label{boxdef}
 P(N_0)=\left\{\sum_{h=1}^d n_h g_h:\ n_h\in\Z,\ |n_h|\le N_0\right\},
 \qquad d=1+2m,\qquad N_0=10(K+1)R^2 ,
\end{equation}
with generators \(\alpha A\) and \(\Delta B^l a,\Delta B^l A\)
for \(0\le l<m\). Every generator is a multiple of \(A\).
The progression parameters occur in the generators, whereas the
bounds on their coefficients depend only on \(K\).

\begin{lemma}\label{enlarge}
For the sets \(P(N)\) in \eqref{boxdef} there is a finite symmetric
\(Z\subset A\Z\), with \(|Z|\ge4\), such that
\[
 \log |Z|=O(d\log(2dN_0)),\qquad
 |Z\cap(v-Z)|\ge\tfrac34|Z|\quad(v\in P(N_0)).
\]
\end{lemma}
\begin{proof}
Enlarge the coefficient bounds in steps of \(N_0\).
At some step \(1\le n\le n_0=(100d(N_0+1))^2\) we must have
\[
 |P((n+1)N_0)|\le\tfrac54 |P(nN_0)|.
\]
Otherwise \((5/4)^{n_0}<|P((n_0+1)N_0)|\le(2(n_0+1)N_0+1)^d\),
which is impossible. Indeed the logarithm on the left exceeds
\(n_0/5\), while that on the right is at most \(2d\log n_0<n_0/5\).
Take \(Z=P(nN_0)\). It contains at least \(2N_0+1\) multiples of
the nonzero generator \(\alpha A\), and the same upper bound gives
the asserted estimate on \(\log |Z|\). Both \(Z\) and \(v-Z\) fit in
\(P((n+1)N_0)\), so their overlap has size at least
\(2|Z|-5|Z|/4\). This counts distinct integers throughout, allowing
arbitrary coincidences among their representations.
\end{proof}

This is how the size of a shift drops out of the count. For example,
replacing a generator by a much larger integer can spread the points
far apart, but there are still at most \((2nN_0+1)^d\) coefficient
vectors. The overlap bound holds for the integers they represent.

Use \(m\) places as before, now with digits \(z\in Z\) and pairs
\[
 (z-\min Z,\ \alpha ta z+z^2).
\]
At a shift \(\rho_{ijk}\) a collision of distinct digits is equivalent
to \(z+z'=\rho_{ijk}-\alpha ta\). At early depth \(k=t\) this is the
reflection \(z'=v_{ijk}-z\). By Lemma~\ref{enlarge} the number of
outputs is at most
\[
 |Z|-\tfrac12(3|Z|/4-1)\le3|Z|/4 .
\]
At retained depths the right side of the collision equation is
\(\alpha(k-t)a\bmod A\), nonzero since \(A\mid\Delta\) and
\((\alpha,\Delta)=1\). The left side is a multiple of \(A\).
Choose a new radix exceeding the digit diameter and the absolute
retained projection differences as in \eqref{digit}. Denote the
pairs so obtained by \((U'_\ell,V'_\ell)\). With \(D_2=|Z|^m\)
and \(D=D_1D_2\), \eqref{e0} and Lemma~\ref{enlarge} give
\begin{equation}\label{size}
 \log D_1=O(K^3\log H),\qquad \log D_2=O(K^5\log H).
\end{equation}
Indeed \(d,m=O(K^2)\) and \(\log N_0=O(K\log H)\).

\subsection{Counting the possible early vectors}

Apply the construction of \eqref{crt} to \(y_0\bmod W_1\)
and shifts \(\rho_{ijk}\), with
\[
 r_\ell=\beta+\Delta' U'_\ell,\qquad C'_\ell=\Delta' V'_\ell,\qquad
 \tau_{\ell ijk}=r_\ell\rho_{ijk}-C'_\ell .
\]
Also take \(\Delta'\) divisible by \(\Delta\) and by every prime
up to \(2D\). The resulting variable \(n\) lies in a class modulo
\(W_2=W_1\prod_\ell r_\ell^2\). Put
\[
 y_\ell=\frac{n-C'_\ell}{r_\ell},\qquad
 x_{\ell i}=\frac{y_\ell-C_i}{q_i},\qquad
 m_{\ell ij}=\frac{x_{\ell i}-B_j}{d_j}.
\]
These are integers, positive for large \(n\), and
\begin{equation}\label{chain}
 m_{\ell ij}+k=\frac{x_{\ell i}+h_{jk}}{d_j}
 =\frac{y_\ell+\rho_{ijk}}{q_i d_j}
 =\frac{n+\tau_{\ell ijk}}{r_\ell q_i d_j}.
\end{equation}
Through \(H\) the quotient is coprime to all three denominators.
At retained positions it has no row prime divisor at all, since
each stage excluded the other primes from that stage. All the retained
\(\tau_{\ell ijk}\) are distinct.

Index the tests by \(\nu=(\ell,i)\) and set
\[
 I_\nu(n)=\sum_j\sigma_j\TT(m_{\ell ij}),\qquad
 A_\nu(n)=L\sum_{k=1}^K b^{-k}\sum_j\sigma_j F(m_{\ell ij}+k).
\]
By \eqref{delete} and \eqref{chain}, at early depths the coefficient is
\begin{align}
 F(m_{\ell ij}+k)
 &=F(x_{\ell i}+h_{jk})-G_{d_j}(y_\ell+\rho_{ijk})\notag\\
 &\quad+J_{d_jq_i}(n+\tau_{\ell ijk})-w_{d_jq_i r_\ell}.
 \label{four}
\end{align}
The \(F\) terms cancel by \eqref{balance}. The last terms are fixed.
To determine the vector \(A(n)\) modulo one we need only the middle
two counts modulo \(b^K\), since \(L\) is integral and \(k\le K\).

Hold \(\ell,j,k\) fixed. As \(i\) varies there are at most
\(D_1(3/4)^u\) arguments of the same \(G_{d_j}\). For the \(J\) terms
instead hold \(i,j,k\) fixed, so \(q_i\) stays fixed as well.
As \(\ell\) varies there are at most \(D_2(3/4)^u\) arguments of
the same \(J_{d_jq_i}\). Each family therefore requires at most
\(KsD(3/4)^u\) residues. Listing every assignment gives
\begin{equation}\label{list}
 \log|\mathcal A|\le 2K^2(\log b)sD(3/4)^u=o(D)
\end{equation}
because \(12^{1/4}(3/4)^{10}<1\). No independence among these
counts is assumed. Fix the bits supplied by Lemma~\ref{bit}.
For \emph{every} sufficiently large \(n\) in our class,
\eqref{lower} now holds with \(a=A(n)\bmod1\).

\section{How to produce a half at one position}\label{marks}

The bits are now fixed. In test \(\nu=(\ell,i)\) take the position
\(j=0,k=\kappa\) as the signal and put
\(\tau_\nu^*=\tau_{\ell i0\kappa}\). Its sign is positive.
Each selected divisor of \(m_{\ell i0}+\kappa\) contributes
\(Lb^{-\kappa}\), so to produce \(1/2\) we want about
\begin{equation}\label{target}
                          M=\frac{b^\kappa}{2L}
\end{equation}
selected divisors. To produce zero we can afford a bounded number.

\subsection{Why we prescribe cubes}

In \eqref{delete} we wanted a prime to occur exactly once. Here we
want to count \emph{all} selected powers of each prime we prescribe.
For instance, making a number divisible by \(2\) and \(3\) does
not ensure that \(12\) or \(18\) divides it. Making it divisible by
\(2^3 3^3\) ensures divisibility by every allowed exponent supported
on those two primes.

Write \(\operatorname{supp}(a)\) for the set of prime divisors of
\(a\). For a finite set \(V\) of primes define
\[
 c(S)=\#\{a\in E:\operatorname{supp}(a)=S\},\qquad
 e(V)=\sum_{S\subseteq V}c(S).
\]
The weights \(c(S)\) are at most \(3,3,1\) for \(|S|=1,2,3\)
respectively, and zero otherwise. If we mark the primes in \(V\)
and prescribe divisibility by their cubes, their contribution to
the count is exactly \(e(V)\). Other prime divisors may still occur.

Two difficulties remain. First, we cannot insist on disjoint marks
at different signals. If the selection consists of \(6p\) for
infinitely many primes \(p>3\), we need \(2,3\) every time. We
therefore allow a fixed set \(\Gamma\) of at most two primes at
every signal. Even with all powers allowed,
\[
 e(\{2,3\})\le9
 \quad\text{from}\quad 2,4,8,\quad 3,9,27,\quad 6,12,18.
\]
This explains both the reservation of \(\Gamma\) in Section~\ref{rows}
and the small cost when the bit is zero.

Second, a prime outside the marks can complete many selected
divisors. For a nonempty set \(O\) of outside primes put
\[
 \Lambda_O(V)=\sum_{S\subseteq V}c(S\cup O).
\]
This counts the selected exponents whose prime divisors outside
\(V\) are exactly \(O\), including exponents using no mark at all.
It bounds their actual contribution even if their powers do not
all divide the argument. For three outside primes the bound is one.
For one or two we need a saving over \(M\).

\subsection{Choosing the marks}

Suppose three groups of \(t\) primes supply all \(t^3\) products
with one prime from each. A new prime can complete at most
\(\binom{3t}{2}\) pairs, and the smaller supports add at most
\(3+9t\). We gain a power of \(t\). At the opposite extreme, if
the selection consists of disjoint triples, we need three marks
per triple but no outside prime completes a marked pair. We use
this tradeoff in three cases.

\begin{lemma}\label{witness}
There are a set \(\Gamma\) of at most two primes and a number
\(\delta>0\), depending only on \(E\), with the following property.
For all sufficiently large \(M\) and every positive integer \(D\)
we can choose sets \(V_\nu=\Gamma\cup T_\nu\), \(1\le\nu\le D\),
of size \(O_E(M)\) such that
\[
                e_\nu=e(V_\nu)=M+O_E(M^{2/3}).
\]
The \(T_\nu\) are disjoint from \(\Gamma\) and one another and may
avoid any prescribed finite set. Write \(T=\bigcup_\nu V_\nu\).
There is a set \(\BB\) of primes outside \(T\), of size bounded
by a polynomial in \(|T|\) depending only on \(E\), such that for
all \(\nu\) and distinct primes \(x,y\) outside \(T\cup\BB\),
\[
 \Lambda_{\{x\}}(V_\nu)\le\lambda_1,\qquad
 \Lambda_{\{x,y\}}(V_\nu)\le\lambda_2,\qquad
 \lambda_1,\lambda_2\ll_E M^{1-\delta}.
\]
\end{lemma}

\begin{proof}
It suffices first to exceed \(M\). Keep \(\Gamma\) and successively
remove a prime whose removal costs the least weight, stopping just
before the weight would fall to at most \(M\). This step exists
since \(e(\Gamma)\le9\). At the stopping point put \(t=|V|\) and
\(e=e(V)\). Summing the costs of removal counts each exponent at
most three times. Thus
\[
 0<e-M\le\frac{3e}{t-|\Gamma|},\qquad
 M<e\le 3t+3\binom t2+\binom t3 .
\]
It follows first that \(t\gg M^{1/3}\), then that \(e\le2M\) for
large \(M\), and finally that \(e-M=O(M^{2/3})\). In each case
trim all sets this way before forming \(T\) and \(\BB\).

\paragraph{Case 1. Three large sets with all cross products.}
Suppose there are three disjoint sets of arbitrarily large common
size with every product of one prime from each in \(E\).
This persists after any finite deletion by starting with larger
sets. Take \(\Gamma=\varnothing\) and use sets of size
\(\lfloor M^{1/3}\rfloor+1\) on each side. Their union has weight
greater than \(M\). Repeat outside all previous choices. For
\(u=|V_\nu|=O(M^{1/3})\) the bounds
\[
 \Lambda_{\{x\}}(V_\nu)\le 3+3u+\binom u2,\qquad
 \Lambda_{\{x,y\}}(V_\nu)\le3+u
\]
suffice without exceptions.

\paragraph{Case 2. Many primes complete the same sets.}
Suppose Case 1 fails, and fix \(h\ge2\) for which its three sets
of size \(h\) do not exist. Form a bipartite graph whose left
vertices are primes and whose right vertices are \emph{both}
singletons and unordered pairs of primes. Join \(x\) to \(S\) if
\(x\notin S\) and \(c(S\cup\{x\})>0\). The singleton columns
are necessary, for example, when every exponent has the form
\(p^2q\).

For Case 2 assume that this incidence graph contains \(K_{t,t}\)
for arbitrarily large \(t\), meaning \(t\) vertices on each side
with all cross edges.

The \emph{link} of a prime \(c_0\) is the graph on other primes
with edges \(\{y,z\}\) when \(c_0yz\in E\). If some \(c_0\) has
arbitrarily large complete bipartite graphs in its link, take
\(\Gamma=\{c_0\}\) and use \(c_0\) with both sides of such a graph.
We can avoid any finite set on the two sides.

Otherwise take \(\Gamma=\varnothing\). We claim that arbitrarily
large complete bipartite graphs survive the deletion of any finite
set \(B_0\) of primes, including every right vertex meeting \(B_0\).
If no \(K_{t_0,t_0}\) survived, start with an arbitrarily large
complete bipartite graph and remove \(B_0\) from the left. Once
at least \(t_0\) vertices remain there, fewer than \(t_0\) right
sets can avoid \(B_0\). At most \(|B_0|\) of the sets meeting
\(B_0\) are singletons. Along a subsequence some fixed \(c_0\in B_0\)
therefore occurs in unboundedly many right pairs. Their distinct
other endpoints and the remaining left vertices give arbitrarily
large complete bipartite graphs in the link of \(c_0\), a
contradiction.

Use \(t=\lfloor\sqrt M\rfloor+1\) vertices on each side in either
construction. In the link we get \(t^2\) triples. In the incidence
graph the right sets may overlap one another, but each union of a
left prime and a right set contains just one chosen left prime.
Hence the \(t^2\) unions are distinct and have positive weight.
In either construction we use \(O(\sqrt M)\) primes and can repeat
the choice outside the earlier private sets.

Exclude each \(x\notin T\) whose link on \(T\) contains \(K_{h,h}\).
Any fixed disjoint sides of size \(h\) can occur for at most \(h-1\)
such \(x\), since \(h\) of them would supply the missing third set.
Hence \(|\BB|\le(h-1)\binom{|T|}{h}^2\).
For any remaining outside \(x\) the link on \(V_\nu\), of size
\(u=O(\sqrt M)\), has \(O_h(u^{2-1/h})\) edges. Indeed any \(h\)
vertices have at most \(h-1\) common neighbors, so
\(\sum_v\binom{\deg v}h\le(h-1)\binom uh\).
Since \(a^h\ll_h 1+\binom ah\) for nonnegative integers \(a\),
H\"older's inequality gives \(\sum_v\deg v\ll_h u^{2-1/h}\).
Including smaller supports, we obtain
\[
 \Lambda_{\{x\}}(V_\nu)\le3+3u+O_h(u^{2-1/h})\ll_h M^{1-1/(2h)},
 \qquad \Lambda_{\{x,y\}}(V_\nu)\le3+u .
\]

\paragraph{Case 3. The incidence graph omits some \(K_{h,h}\).}
Fix such an \(h\ge2\). Infinitely many supports of the same size
have positive weight, since each weight is at most three.
We can find infinitely many of these supports with a common part
\(\Gamma\) and pairwise disjoint nonempty remainders. Indeed, choose
disjoint supports greedily. If this process stops, their finite
union meets every support under consideration, so some prime
belongs to infinitely many. Restrict to those supports, set aside
that prime and repeat. Distinct singletons are already disjoint,
so at most two primes are set aside. Use
\(\lfloor M\rfloor+1\) remainders per test, skipping those meeting
any forbidden or previously used primes. Together with \(\Gamma\)
they give weight greater than \(M\).

We must use the incidence graph in both directions. Exclude each
\(x\notin T\) adjacent to at least \(h\) nonempty right sets contained
in \(T\). Also exclude both endpoints of each pair outside \(T\)
adjacent to at least \(h\) primes in \(T\). The second exclusion
controls a pair that completes many marked singletons even when
neither endpoint completes many marked sets by itself.

On either side any \(h\) vertices have at most \(h-1\) common
neighbors. For \(t=|T|\) the union of these exclusions has size
\[
 |\BB|\le(h-1)\left[\binom{t+\binom t2}{h}+2\binom th\right].
\]
A remaining prime contributes at most three by itself and at most
three for each of at most \(h-1\) adjacent marked sets. A remaining
pair contributes at most three by itself and at most one per
adjacent marked prime. Thus \(\lambda_1=3+3(h-1)\) and
\(\lambda_2=3+(h-1)\) suffice.
\end{proof}

\subsection{Prescribing divisors at all the signals}\label{exceptions}

Use the choice of \(\Gamma\) in Lemma~\ref{witness} from the outset.
After the two changes of variable, take all \(p\in T_\nu\) larger
than the row primes, the total number of retained positions and
every absolute difference of retained shifts. If \(\xi_\nu=1\)
impose \(n\equiv-\tau_\nu^*\pmod{p^3}\). Even modulo \(p\) no
other retained position is hit. If \(\xi_\nu=0\), choose a residue
modulo \(p\) missing every retained position and lift it to one
class modulo \(p^3\).

For \(p\in\Gamma\), both steps \(\Delta,\Delta'\) are divisible by
\(p^3\). Thus all signal shifts are congruent to
\(\beta\alpha h_{0\kappa}\pmod{p^3}\), and one congruence on \(n\)
gives divisibility by \(p^3\) at every signal. All denominators
in \eqref{chain} are coprime to the marks, so the prescribed
divisibilities pass to the quotients.

Discard any row primes from \(\BB\), since the retained quotients
already avoid them. At each remaining \(p\in\BB\) we want to avoid
all signal positions. We also need to limit how often \(p\) divides
the arguments elsewhere. Choose independently and uniformly from
the residues missing all the signals. We verify that at least half
the residues are available.
\begin{itemize}
\item For \(p\le2D_1\) both \(\Delta,\Delta'\) are multiples of \(p\).
All signals forbid the same residue.
\item For \(2D_1<p\le2D\) the second step \(\Delta'\) is a multiple
of \(p\). Reducing \(\tau_\nu^*\) modulo \(p\) leaves at most \(D_1\)
possibilities, one for each \(i\).
\item For \(p>2D\) even \(D\) forbidden residues leave more than half.
\end{itemize}
Thus a specified residue has probability at most \(2/p\). The middle
range is important since \(D_2\) was unknown when we chose \(\Delta\).

All these prescriptions and the row congruences are compatible.
Their common modulus is
\[
 W=W_2\prod_{p\in T}p^3\prod_{p\in\BB}p .
\]
Since \(|T|\ll_E D(1+M)\), the polynomial bounds of
Lemma~\ref{witness} and \eqref{size} give
\begin{equation}\label{cost}
 P_K=1+\log(2+sD)+\log(2+\omega(W))=O_{b,L,E}(K^5\log H).
\end{equation}
Only the number of primes in the modulus enters this estimate.
The modulus itself may be much larger.

\section{One sample with bounded third moments}\label{sieve}

The remaining prime divisors are those outside \(W\). The number
of selected divisors they can form grows at most cubically. We therefore need the
third moment version of the common sample in \cite[\S6, Lemma~3]{pairs}.
The key change is to retain the counting estimate after specifying
residues at three primes. We give the details, since the number of
rows can be very large and a separate sample for each row would
not suffice.

\begin{lemma}\label{sample}
Fix \(N\ge1\) integer affine functions \(w_i(k)\) and any class
modulo \(W\ge1\). Let \(J_X=\lceil10\log\log X\rceil\). For all
sufficiently large \(X\), there is a nonempty subset of this class
in \((X,2X]\) on which uniform sampling gives
\begin{equation}\label{mom}
 \E(1+Z_{i,k})^3\ll(k+\log(2N))^3,\qquad
 Z_{i,k}=\#\{p:p\nmid W,\ p\mid n+w_i(k)\},
\end{equation}
simultaneously for \(1\le i\le N,\ 1\le k\le J_X\).
The implied constant is absolute. The threshold for \(X\) may
depend on all the fixed data.
\end{lemma}

\begin{proof}
The sample will exclude small prime divisors at many depths in every
row. At small primes there are too few residues to exclude all
depths. At large primes the product of the moduli needed for complete
inclusion-exclusion would be too large to control. We limit the
depth range at the former primes and truncate inclusion-exclusion
in successive blocks at the latter.

\paragraph{The exclusions.}
Let \(z_j=X^{2^{-j}}\). Use blocks \(z_{j+1}<p\le z_j\) from
\(j_0=\lceil c\log(2N)\rceil\) to the last \(j_1\) with \(z_j\ge2\),
where \(c\) is a sufficiently large absolute constant.
Omit primes dividing \(W\). For each remaining prime of block \(j\)
forbid the residues
\[
 -w_i(t)\pmod p,\qquad i\le N,\quad
 1\le t\le\min(j,\lfloor p/(2N)\rfloor).
\]
Write \(\nu_p\le\min(Nj,p/2)\) for the number of distinct forbidden
residues. We take all survivors in the given progression as our sample.

First consider the model of independent uniform residues at the
primes involved. In a block let \(R_j\) count forbidden hits,
\(\mu_j=\E R_j=\sum_p\nu_p/p\), and let \(P_j\) be the probability
of no hits. Then
\[
 \mu_j\le4Nj,\qquad P_j=\prod_p(1-\nu_p/p)\ge e^{-2\mu_j}.
\]
Indeed \(\sum_{\sqrt z<p\le z}1/p\le4\) for \(z\ge2\).
To see this, use \(\lfloor z/p\rfloor\ge z/(2p)\) in
\(\sum_{p\le z}\lfloor z/p\rfloor\log p\le\log(\lfloor z\rfloor!)\le z\log z\).
In particular \(P'=\prod_j P_j\ge\exp(-O(N(j_1+1)^2))=X^{-o(1)}\)
as \(X\to\infty\) with \(N\) fixed.

\paragraph{Short upper and lower bounds.}
Let \(a_j=200N(j+1)\) and use
\(U_j=\sum_{t=0}^{a_j}(-1)^t\binom{R_j}{t}\).
The even and odd Bonferroni bounds give
\[
  U_j-B_j'\le\mathbf1_{\{R_j=0\}}\le U_j,\qquad
  B_j'=\binom{R_j}{a_j}.
\]
Independence and expansion over distinct primes give
\[
 \E B_j'\le\frac{\mu_j^{a_j}}{a_j!}
 \le(e\mu_j/a_j)^{a_j}\le 2^{-j-6}P_j ,
\]
using \(e\mu_j/a_j\le e/50\) and \(P_j\ge e^{-8Nj}\).
For the indicator of survival in every block an upper bound is
\(\prod_j U_j\), and a lower bound is
\[
 \prod_j U_j-\sum_j B_j'\prod_{l\ne j} U_l .
\]
Indeed telescope the difference of the two products of upper bounds
and true indicators, using nonnegativity of the upper bounds.
Independence across blocks and \(\sum_{j\ge j_0}2^{-j-6}<1/32\)
give model means at most \(2P'\) for the upper bound and at least
\(0.9P'\) for the lower bound.

\paragraph{Counting in the progression.}
Each expanded term specifies one residue at each of a set of
distinct primes outside \(W\). Counting consecutive progression
indices by the Chinese remainder theorem gives its model probability
with absolute error \(O(W/X)\). Counting terms with multiplicity,
there are at most
\begin{equation}\label{terms}
 O(1+j_1)\prod_{j=j_0}^{j_1}(1+Njz_j)^{a_j}
 \le X^{1/16+o(1)}
\end{equation}
terms. In each block there are at most \(z_j\) primes, at most
\(Nj\) choices per hit and at most \(a_j\) hits in a term. Choose
\(c\) large enough that \(\sum_{j\ge j_0}a_j2^{-j}<1/16\) for
every \(N\ge1\). This bounds the contribution of \(\log z_j\) to
the logarithm in \eqref{terms}. The rest is \(o(\log X)\) for
fixed \(N\), since \(j_1=O(\log\log X)\). The survival probability
in the progression is consequently at least \(P'/2\) for large \(X\).

Now prescribe one residue modulo a squarefree \(f\) coprime to \(W\)
with at most three prime factors. For an upper bound drop the
exclusions at the primes of \(f\). The model survival product
increases by at most \(2^3\), and the bound for the number of terms
is unchanged. Appending the residue modulo \(f\) multiplies each
model term by \(1/f\) with the same \(O(W/X)\) counting error.
Dividing by the survival lower bound gives, on our sample,
\begin{equation}\label{three}
 \Pr(n\equiv a\bmod f)\ll f^{-1}+X^{-2/3}.
\end{equation}
Indeed \(WX^{-15/16+o(1)}/P'\le X^{-2/3}\) eventually. The threshold
is independent of the chosen \(a,f\).

\paragraph{From three residues to the third moment.}
Fix \(i,k\). No prime outside \(W\) in
\(2Nk<p\le z_{\max(j_0,k)}\) can divide \(n+w_i(k)\).
The possible divisors up to \(X^{1/8}\) thus have reciprocal sum
\(O(k+\log(2N))\). Below \(2Nk\) use the harmonic sum, and above
the excluded range use the bound four per block, including the
blocks before \(j_0\). If \(Z'\) counts these divisors, expand
\(\binom{Z'}t\) for \(1\le t\le3\). For each set of \(t\) primes
we prescribe one residue modulo their product. By \eqref{three},
\[
 \E\binom{Z'}t\ll(k+\log(2N))^t+X^{3/8-2/3}.
\]
These three bounds control the cube since
\(z^3=6\binom z3+6\binom z2+z\).
The shifted arguments are positive and at most \(3X\) eventually,
uniformly through \(J_X\), by affinity. They have at most eight
prime factors greater than \(X^{1/8}\) for large \(X\).
This proves \eqref{mom}.
\end{proof}

\section{The contradiction}\label{finish}

Fix \(K\) and all choices except the exceptional residues and \(n\).
Apply Lemma~\ref{sample} with the \(sD\) affine shifts
\(k\mapsto\tau_{\ell ijk}\) in \eqref{chain}.
Take \(X\) large enough for all the finitely many possible classes
modulo \(W\), with \(J_X>H\) and \(0\le m_{\ell ij}\le3X\).
Draw the exceptional residues first, then \(n\) uniformly from the
corresponding sample. Thus differences in sample size do not alter
the residue probabilities.

At a given position write \(Z_*\) for the number of prime divisors
of \(n+\tau_{\ell ijk}\) outside \(W\), and \(Y\) for the number in
\(\BB\). Divisibility at \(p\in\BB\) depends only on the residue chosen
there. Thus \(Y\) is a sum of independent indicators with total mean
at most \(\sum_{p\in\BB}2/p=O(1+\log(2+|\BB|))\), by comparison
with the harmonic sum. Its \(t\)-th binomial moment is at most
\((\E Y)^t/t!\). Using this for \(t=1,2,3\) and applying
\eqref{mom} conditionally gives
\begin{equation}\label{combined}
 \E(1+Y+Z_*)^3\ll (k+P_K)^3\qquad(k\le J_X).
\end{equation}
No independence of \(Y\) and \(Z_*\) is needed.

\paragraph{The signal.}
At \(j=0,k=\kappa\) the marked prime divisors of the quotient in
\eqref{chain} form \(V_\nu\) if \(\xi_\nu=1\), and \(\Gamma\)
otherwise. Each occurs to at least the third power. The exact
contribution to \(F\) supported on the marks is therefore
\[
       e_\nu^*=\xi_\nu e_\nu+(1-\xi_\nu)e(\Gamma).
\]
There are no row primes or exceptional primes in the quotient.
Group all other selected divisors by the set of their prime factors
outside \(W\). There are at most \(Z_*\) such primes. Lemma~\ref{witness}
applies also to the smaller set \(\Gamma\) by monotonicity, so
\[
 0\le F(m_{\ell i0}+\kappa)-e_\nu^*
 \le\lambda_1 Z_*+\lambda_2 Z_*^2+Z_*^3 .
\]
Set \(P=K+P_K\). By \eqref{combined} the first two moments of
\(Z_*\) here are \(O(P)\) and \(O(P^2)\).
Since \(Lb^{-\kappa}=1/(2M)\), the weight from the marks is
\(1/2+O_E(M^{-1/3})\) for bit one and at most \(9/(2M)\)
for bit zero. Hence the mean absolute error in the signal relative
to \(\xi_\nu/2\) is
\begin{equation}\label{signal}
 O_{b,L,E}\!\left(M^{-1/3}
   + b^{-\kappa}(\lambda_1 P+\lambda_2 P^2+P^3)\right).
\end{equation}
Each test has just one signal. In particular the factors
\(\lambda_1,\lambda_2\) are charged once in that test.

\paragraph{All other positions.}
At any other retained position at most the two primes of \(\Gamma\)
can recur among the marks, and no row prime divides the quotient.
Thus \(F\ll(2+Y+Z_*)^3\). By \eqref{combined} the total contribution
in mean absolute value is
\[
 \ll_{b,L} s\sum_{k>K} b^{-k}(k+P_K)^3
 \ll_{b,L} s b^{-K}P^3 .
\]
For \(H<k\le J_X\) we allow every prime of \(W\), using
\(F\ll(1+\omega(W)+Z_*)^3\). This part costs at most
\[
 O_{b,L}\!\left(s b^{-H}\big((1+\omega(W))^3+(H+P)^3\big)\right).
\]
Finally \(m_{\ell ij}\le3X\) and the logarithmic bound for \(F\)
from Section~\ref{idea} bound the whole tail past \(J_X\) by
\[
 O_{b,L}\!\left(s b^{-J_X}
    \big((1+\log X)^3+(1+J_X)^3\big)\right)=o_{X\to\infty}(1)
\]
for each fixed \(K\), since \(10\log 2>3\).

\paragraph{Why base two suffices.}
Write \(I_\nu=A_\nu+S_\nu+R_\nu\), where \(S_\nu\) is the weighted
signal and \(R_\nu\) collects all other terms past depth \(K\).
Since \(I_\nu\) is an integer,
\[
 \dx{A_\nu+\xi_\nu/2}\le |S_\nu-\xi_\nu/2|+|R_\nu|.
\]
The expectation bounds are uniform in \(\nu\), so averaging over
the \(D\) tests introduces no factor of \(D\). Let \(X\to\infty\)
first and then \(K=4g\to\infty\).

By \eqref{cost}, \(P=O_{b,L,E}(K^5\log K)\). Since \(M\) grows
exponentially and \(\lambda_i/M\ll_E M^{-\delta}\), the signal
error in \eqref{signal} vanishes. The other retained terms cost
at most a polynomial in \(K\)
times \((12/16)^g\) by \eqref{budget}. The cost beyond \(H\) up to
\(J_X\) is at most
\[
 \exp\!\big(-(\log b)K^8+O_{b,L,E}(K^5\log K)\big).
\]
Thus the expected average distance can be made smaller than \(1/16\).
But \eqref{lower} and \eqref{list} give a lower bound of \(1/16\)
for every sampled \(n\). This contradiction proves
Theorem~\ref{main}.\hfill\(\square\)

\section*{Verification}

An independent Codex review of the December~11, 2026 combined
draft checked the proofs and exposition of Theorem~\ref{main} and
Corollary~\ref{counter} and found no gap. It reproduced the finite
checks independently and took the cited theorems as given.

From the root of the accompanying verification archive run
\begin{verbatim}
python3 checks/check_divisors.py
python3 checks/check_projections.py
python3 checks/check_mixed_signals.py
\end{verbatim}
The first program checks \eqref{delete} one exponent at a time,
the worked example and the sparse case of Lemma~\ref{witness}.
It tests \(637\,440\) individual contributions to the identity.
On four primes it checks all \(8\,768\) support patterns whose
incidence graphs contain no \(K_{2,2}\), with every choice of marks.
The second checks the signed rows through depth 128 for one to
four blocks, both reflections including dependent generators, and
finite examples of the moment and inclusion-exclusion estimates.
The third checks both changes of variable in \eqref{chain} with
two common prime cubes and all sixteen bit assignments on four
signals. Its \(4\,096\) samples include every combination of
valuations from zero to three on three outside primes at each
signal in turn. The archive includes the expected output.

\end{document}